\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathrsfs,microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\pten}{\widehat\otimes_\pi}
\DeclareMathOperator{\AM}{AM}

\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\Tr}{Tr}

\hypersetup{pdftitle={A separable amenable operator algebra not isomorphic to a C*-algebra},pdfauthor={Laurent W. Marcoux; Adi Tcaciuc; Yuanhang Zhang}}
\begin{document}
\baselineskip18pt
\emergencystretch=2em
\raggedbottom
\title[Separable amenable algebras]{A separable amenable operator algebra\\not isomorphic to a $C^*$-algebra}
\author[L.~W.~Marcoux]{Laurent W. Marcoux}
\address{Department of Pure Mathematics, University of Waterloo,
Waterloo, Ontario N2L 3G1, Canada}
\email{Laurent.Marcoux@uwaterloo.ca}
\author[A.~Tcaciuc]{Adi Tcaciuc}
\address{Department of Mathematics and Statistics, MacEwan University,
Edmonton, Alberta T5J 4S2, Canada}
\email{tcaciuca@macewan.ca}
\author[Y.~Zhang]{Yuanhang Zhang}
\address{School of Mathematics, Jilin University,
Changchun 130012, People's Republic of China}
\email{zhangyuanhang@jlu.edu.cn}
\date{9 December 2026 (version 6)}

\begin{abstract}
For every $\varepsilon>0$, we construct a norm-separable unital
operator algebra on a separable Hilbert space with amenability
constant at most $1+\varepsilon$ which is not Banach-algebra
isomorphic to a $C^*$-algebra. The algebra embeds completely
isometrically into a countable product of full matrix algebras.
The construction uses a sequence of infinite-dimensional
subhomogeneous operator algebras, each individually similar to a
nuclear $C^*$-algebra, whose amenability constants are uniformly
bounded while their optimal similarity costs grow exponentially.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

An operator algebra is a norm-closed subalgebra of $\B(H)$ for a
complex Hilbert space $H$. The relation between amenability and
selfadjointness is a natural structural question for such algebras.
Johnson introduced amenability for Banach algebras in
\cite{J72}. For $C^*$-algebras, the theorems of Connes and Haagerup
identify amenability with nuclearity \cite{C78,H83}. This led to the
question whether every amenable operator algebra is Banach-algebra
isomorphic to a $C^*$-algebra. The question has circulated since the
1980s; its history and several positive results are discussed in
\cite{MP16,CM19}.

There are substantial classes in which amenability does imply a
$C^*$-algebra structure. Marcoux and Popov proved that every
commutative amenable operator algebra is similar to a commutative
$C^*$-algebra \cite{MP16}. Gifford obtained similarity results for
algebras of compact operators from the total reduction property
\cite{G06}. This property says that, in every bounded representation
on a Hilbert space, each closed invariant subspace has a closed
invariant complement. Clou\^atre and Marcoux proved a corresponding result for
weak-$*$ closed subalgebras of products of matrix algebras having
the total reduction property \cite{CM19}. These results
show that both the representation of an algebra and the manner in
which its finite-dimensional pieces are assembled matter.

Choi, Farah and Ozawa gave a negative answer without a separability
assumption \cite{CFO14}. Their algebra is a unital subalgebra of
$\ell^\infty(\N,M_2)$ with density character $\aleph_1$, and its
amenability constant can be made arbitrarily close to one.
Moreover, their construction is an increasing union, after closure,
of separable algebras with uniformly bounded similarities to
$C^*$-algebras. Their Theorem~8 explains why the same construction
does not yield a separable example. The norm-separable case is the
question addressed here.

All isomorphisms in this paper are complex Banach-algebra
isomorphisms: they are multiplicative bounded linear bijections
with bounded inverse. In particular, the conclusion below excludes
an abstract $C^*$-algebra model as well as spatial similarity to a
selfadjoint algebra. The amenability constant $\AM(A)$ is defined
using bounded approximate diagonals in the ordinary Banach
projective tensor product; the precise definition is recalled in
Section~\ref{prelim}.

\begin{theorem}\label{main}
For every $\varepsilon>0$, there are a separable Hilbert space $H$
and a norm-separable unital operator algebra $\A\subseteq\B(H)$
such that
\[
                 1<\AM(\A)\le1+\varepsilon,
\]
but $\A$ is not Banach-algebra isomorphic to any $C^*$-algebra.
The algebra $\A$ can be realized completely isometrically as a
closed unital subalgebra of $\prod_{n\ge1}M_{r_n}$, where each
$r_n$ is finite.
\end{theorem}

The endpoint $\AM(A)=1$ is rigid: a unital operator algebra
with this constant is selfadjoint. This case is recorded among
the known positive results in~\cite{CFO14}; Appendix~\ref{app:one}
includes a direct proof. Thus the upper bound $1+\varepsilon$
in Theorem~\ref{main} cannot be replaced by one.

The construction rests on a quantitative separation between
amenability and similarity. For a concrete operator algebra $E$,
let $s(E)$ be the infimum of $\norm S\norm{S^{-1}}$ over all
invertible operators $S$ such that $SES^{-1}$ is selfadjoint.
For $a>0$, put
\begin{equation}\label{eq:constants}
                         R(a)=a+\sqrt{1+a^2}>1.
\end{equation}
The finite stages of the construction have the following
properties.

\begin{theorem}\label{quant}
For every $a>0$, the algebras defined in Section~\ref{construction},
\[
              E_j(a)\subseteq C([0,1]^j,M_{2^{j+1}}),
              \qquad j\ge1,
\]
are unital, norm separable
and infinite dimensional. Each is individually similar to a
nuclear $C^*$-algebra, and the dimensions of its irreducible
representations are exactly $2,4,\ldots,2^{j+1}$. They satisfy
\begin{equation}\label{eq:main-AM}
                         \AM(E_j(a))\le R(a)^2.
\end{equation}
In their countable dense evaluation representations,
\begin{equation}\label{eq:main-bounds}
 R(a)^{\lceil j/2\rceil}\le s(E_j(a))\le R(a)^j.
\end{equation}
In particular $s(E_1(a))=R(a)$. Every finite joint evaluation
image of $E_j(a)$ has a similarity to a selfadjoint algebra of
cost at most $R(a)$,
independently of $j$ and of the chosen finite set of points.
\end{theorem}

For example, $a=1$ gives
\[
 \AM(E_j(1))\le3+2\sqrt2,\qquad
 s(E_j(1))\ge(1+\sqrt2)^{\lceil j/2\rceil}.
\]
The upper bound on amenability is independent of the number of
matrix degrees. The lower bound on similarity tends to infinity.
Since $R(a)^2\to1$ as $a\downarrow0$, the same construction gives
the constant $1+\varepsilon$ in Theorem~\ref{main}.

\subsection*{Strategy of the proof}

We begin with $E_0=M_2$. At stage $j$, a section over
$[0,1]^j$ has boundary values determined by the same element
$b\in E_{j-1}$: one face carries $b\otimes I_2$, and the opposite
face carries
$T_j(b\otimes I_2)T_j^{-1}$. Here
\[
 T_j=I+a\bigl(I_2^{\otimes(j-1)}\otimes e_{12}\otimes e_{12}\bigr).
\]
These shears commute. An explicit continuous similarity removes
the boundary twists recursively and has cost at most $R(a)^j$.
This gives the upper bound and identifies the irreducible
dimensions. A separate argument is needed to bound the optimal
cost from below.

To prove uniform amenability, we identify the centre as a scalar
function algebra $C(Y_j)$ and compute the norms of the central
quotient fibres. At any one fibre, all but one of the shears
commute with the matrix parameter and disappear. The resulting
fibre norm is within the factor $R(a)$ of a full matrix norm.
We then prove the exact formula
\[
 \AM(A)=\sup_{y\in Y}\AM(A/\overline{I_yA})
\]
for locally $C(Y)$-convex unital Banach algebras with a contractive
central $C(Y)$-action. The compact-base case of Paravicini's
tensor theorem~\cite{Par08}, proved in Appendix~\ref{app:tensor},
allows us to patch approximate diagonals without increasing their
bound in the balanced projective tensor product. Averaging over
the centre removes the balancing errors in the ordinary
projective tensor product.

The lower bound uses an arbitrary $C^*$-model and its transported
involution. On a full matrix evaluation, that involution is
implemented by a positive metric. On the twisted boundary face,
that metric must induce the already fixed involution on the
quotient. Passing to the next boundary forces a tensor
factorization. One factor selfadjointizes the fixed algebra
$T_a(M_2\otimes I_2)T_a^{-1}$, whose exact similarity cost is
$R(a)$. This gives $s(E_j)\ge R(a)s(E_{j-2})$. The argument
allows arbitrary implementing similarities, including ones that
mix the evaluation summands.

Finally, we form the concrete countable $c_0$-sum of the $E_j$.
Its amenability constant is the supremum of the constants of the
summands. A $C^*$-model of this sum would induce one bounded
involution on all its coordinate ideals. The metric estimates
would then give a uniform bound on $s(E_j)$, which is impossible.
Concrete unitization preserves the amenability bound and gives
the unital algebra in Theorem~\ref{main}.

The proof is organized as follows. Section~\ref{prelim} records
the tensor and direct-sum facts. We define the algebras and their
individual similarities in Section~\ref{construction}.
Section~\ref{sec:centre} proves the uniform amenability bound.
Section~\ref{sec:lower} proves the metric lower bound, and
Section~\ref{finish} completes the construction.

\section{Definitions and direct sums}\label{prelim}

For Banach spaces $U,V$, the projective norm on their algebraic
tensor product is
\[
 \norm z_\pi=\inf\left\{\sum_{k=1}^n\norm{u_k}\norm{v_k}:
                  z=\sum_{k=1}^n u_k\otimes v_k\right\}.
\]
We write $U\pten V$ for its completion. If $A$ is a Banach
algebra, its tensor square has the bimodule actions
\[
 a\cdot(b\otimes c)=ab\otimes c,
 \qquad (b\otimes c)\cdot a=b\otimes ca,
\]
and the multiplication map $\pi:A\pten A\to A$ is given by
$\pi(b\otimes c)=bc$.

\begin{definition}
A bounded approximate diagonal for $A$ is a bounded net
$(m_\lambda)$ in $A\pten A$ satisfying
\[
 a\cdot m_\lambda-m_\lambda\cdot a\longrightarrow0,
 \qquad \pi(m_\lambda)a\longrightarrow a
       \quad(a\in A).
\]
The algebra $A$ is amenable if such a net exists, and
\[
 \AM(A)=\inf_{(m_\lambda)}\sup_\lambda\norm{m_\lambda}_\pi.
\]
The infimum is $+\infty$ when no bounded approximate diagonal
exists. For unital $A$, the multiplication condition is equivalent
to $\pi(m_\lambda)\to1$.
\end{definition}

We use the bounded approximate diagonal characterization of
amenability; see \cite{J72,R02}. For an invertible operator $S$,
write $\cond(S)=\norm S\norm{S^{-1}}$. For a concrete operator
algebra $E\subseteq\B(H)$, set
\[
 s(E)=\inf\{\cond(S):S\in\B(H)\text{ invertible and }
                                  SES^{-1}\text{ selfadjoint}\}.
\]
Again the infimum of the empty set is infinity. We always specify
the concrete representation when discussing $s(E)$. A
$C^*$-model of $E$ means a Banach-algebra isomorphism from $E$
onto a $C^*$-algebra; a spatial similarity is a particular such
model.

An exact diagonal is a tensor satisfying the diagonal identities
without taking a limit. Full matrix algebras with their usual
operator norm have exact diagonals of norm one. Indeed, if $\mu$
is normalized Haar measure on $U(n)$, then
\begin{equation}\label{matrix-diag}
             d_n=\int_{U(n)}u\otimes u^*\,d\mu(u)
\end{equation}
has $\norm{d_n}_\pi\le1$ and $\pi(d_n)=I_n$. Haar invariance
gives $v\cdot d_n=d_n\cdot v$ for every unitary $v$, and hence
for every matrix. Since multiplication is contractive,
$\norm{d_n}_\pi=1$. If $\theta:M_n\to F$ is a unital algebra
isomorphism with $\norm\theta\le L$, then
$(\theta\otimes\theta)d_n$ is an exact diagonal of $F$ with norm
at most $L^2$.

We write $T^{-*}=(T^{-1})^*$ for invertible matrices $T$, and
$\Tr$ denotes the ordinary matrix trace. For a positive invertible
matrix $h$, its condition number is
$\cond(h)=\lambda_{\max}(h)/\lambda_{\min}(h)$.

The next proposition supplies both estimates needed for the
countable direct sum. For a family $(A_j)$ of Banach algebras,
$\bigoplus_j^{c_0}A_j$ consists of sequences $(a_j)$ with
$\norm{a_j}\to0$, with coordinatewise operations and norm
$\sup_j\norm{a_j}$.
\begin{proposition}\label{sum}
Let $(E_j)$ be nonzero unital Banach algebras and let
$A=\bigoplus_j^{c_0}E_j$, with its supremum norm. Then
\begin{equation}\label{am-sum}
 \AM(A)=\sup_j\AM(E_j),
\end{equation}
where infinite values are allowed. If the $E_j$ are unital concrete
operator algebras and $A$ acts on $\bigoplus_jH_j$, then also
\begin{equation}\label{s-sum}
 s(A)=\sup_j s(E_j).
\end{equation}
\end{proposition}

\begin{proof}
Coordinate quotients are contractive surjective homomorphisms. Pushing
an approximate diagonal through a coordinate quotient gives the lower
bound in (\ref{am-sum}). Suppose $C=\sup_j\AM(E_j)<\infty$ and fix
$B>C$. For finitely many coordinates $j\in F$, choose finite tensors
$m_j$ with projective mass less than $B$, approximating the diagonal
relations on prescribed finite sets.

Each tensor has a finite probability-space representation
\[
 m_j=\mathbb E(X_j\otimes Y_j),
 \qquad \norm{X_j},\norm{Y_j}\le\sqrt B.
\]
Indeed, for a decomposition $m_j=\sum_k a_k\otimes b_k$ of mass less
than $B$, assign probability $\norm{a_k}\norm{b_k}/B$ to
$(\sqrt B\,a_k/\norm{a_k},\sqrt B\,b_k/\norm{b_k})$, ignoring zero
terms and assigning the unused probability to $(0,0)$.
Choose these random pairs independently and choose independent signs
$\epsilon_j\in\{-1,1\}$. The random elements
\[
 X=(\epsilon_jX_j)_{j\in F},\qquad
 Y=(\epsilon_jY_j)_{j\in F}
\]
of $A$ have norms at most $\sqrt B$. Sign averaging cancels all
off-diagonal coordinate tensors. Thus
\[
 \mathbb E(X\otimes Y)=\sum_{j\in F}m_j,
 \qquad \left\|\sum_{j\in F}m_j\right\|_\pi\le B.
\]
For a prescribed finite subset of $A$, first choose $F$ to control its
tails, and then make the sum of the finitely many commutator errors
small. Multiplication of the tensor approximates the identity on the
head; the tails are small in the supremum norm. Directing these choices
gives a bounded approximate diagonal of bound $B$. Let $B\downarrow C$.

For (\ref{s-sum}), suppose first that $SAS^{-1}=B_0$ is selfadjoint.
The coordinate identity $p_j\in A$ is a central idempotent, so
$q_j=Sp_jS^{-1}$ is a central idempotent of the $C^*$-algebra $B_0$,
and therefore an orthogonal projection. Its range is $SH_j$.
The restriction $S_j:H_j\to SH_j$ has
\[
 \norm{S_j}\norm{S_j^{-1}}\le\norm S\norm{S^{-1}},
\]
and it carries $E_j$ onto the selfadjoint restriction of $q_jB_0$ to
$SH_j$. Identify that space unitarily with $H_j$. This proves the
lower bound, including similarities which mix the original coordinates.

Conversely, if $K>\sup_j s(E_j)$, choose implementers with condition
number at most $K$ and rescale each so that both its norm and inverse
norm are at most $\sqrt K$. Their direct sum is invertible and carries
$A$ onto the $c_0$-sum of the selfadjoint images. Let $K$ decrease.
\end{proof}

\begin{corollary}\label{counterexample-reduction}
A family of norm-separable, individually $C^*$-similar unital algebras
with uniformly bounded amenability constants and unbounded similarity costs gives a norm-separable amenable
operator algebra $A=\bigoplus_j^{c_0}E_j$ which is not Banach-algebra
isomorphic to a $C^*$-algebra.
\end{corollary}

\begin{proof}
Countably many separable summands give a separable $c_0$-sum. Proposition
\ref{sum} proves amenability and $s(A)=\infty$. If $A$ were isomorphic
to a $C^*$-algebra $B$, then $B$ would be amenable and hence nuclear.
The bounded representation $B\to A\subseteq\B(\bigoplus H_j)$ would
be similar to a $*$-representation by nuclear similarity. One can
adjoin an identity to apply its unital form. This would make $s(A)$
finite, a contradiction. The nuclearity and similarity inputs are the standard
Connes--Haagerup and nuclear similarity theorems; see
\cite{C78,H83,P06,P07} and the discussion in~\cite{CM19}.
\end{proof}

\section{The recursive algebras}\label{construction}

Fix $a>0$, and abbreviate $E_j(a)$ to $E_j$. Let
$X_0=\{*\}$, $X_j=[0,1]\times X_{j-1}$, and
$V_j=(\C^2)^{\otimes(j+1)}$. We order the coordinates of $X_j$
as $(u_j,u_{j-1},\ldots,u_1)$. Put $v=e_{12}\in M_2$ and
\begin{equation}\label{eq:twists}
 T_j=I_{V_j}+a\bigl(I_2^{\otimes(j-1)}\otimes v\otimes v\bigr).
\end{equation}
The nilpotent term squares to zero, so the inverse is obtained by
replacing $a$ by $-a$. We first record a similarity which improves
on conjugation by $T_j^{-1}$ alone.

\begin{lemma}\label{lem:local-upper}
Put
\[
 T_a=I_4+a v\otimes v,\qquad r_a=\sqrt{1+a^2},\qquad
 W_a=(I_2\otimes\operatorname{diag}(1,r_a))T_a^{-1}.
\]
Then $W_aT_a(c\otimes I_2)T_a^{-1}W_a^{-1}=c\otimes I_2$ for
every $c\in M_2$, and
\begin{equation}\label{local-upper}
 \norm{W_a}=\sqrt{r_aR(a)},\qquad
 \norm{W_a^{-1}}=\sqrt{R(a)/r_a},\qquad
 \cond(W_a)=R(a).
\end{equation}
For every even $n=2\ell$, the homomorphism
\[
 \sigma_a^{(n)}(b)=(I_\ell\otimes T_a)(b\otimes I_2)
                           (I_\ell\otimes T_a)^{-1}
 \quad(b\in M_n)
\]
has norm exactly $R(a)$.
\end{lemma}
\begin{proof}
The factor $I_2\otimes\operatorname{diag}(1,r_a)$ commutes with
$c\otimes I_2$, which proves the intertwining identity. On the
span of $e_1\otimes e_1$ and $e_2\otimes e_2$, the matrix $W_a$
is
\[
             \begin{pmatrix}1&-a\\0&r_a\end{pmatrix}.
\]
Its squared singular values are $r_a(r_a-a)$ and $r_a(r_a+a)$.
On the two remaining coordinate vectors $W_a$ acts by $r_a$ and
one. Since $(r_a-a)(r_a+a)=1$, all four squared singular values
are
\[
                   r_a/R(a),\quad 1,\quad r_a^2,\quad r_aR(a),
\]
in increasing order. This proves~\eqref{local-upper}.
The same formulas hold for $a=0$, with $W_0=I_4$ and $R(0)=1$.

The amplification $I_\ell\otimes W_a$ has the same condition
number and carries $\sigma_a^{(n)}(b)$ to $b\otimes I_2$.
Consequently $\norm{\sigma_a^{(n)}}\le R(a)$. For the reverse
bound take $b=I_\ell\otimes z$, where
$z=\operatorname{diag}(1,-1)$. On the indicated two-dimensional
subspace, $\sigma_a^{(2)}(z)$ has matrix
\[
                   \begin{pmatrix}1&-2a\\0&-1\end{pmatrix},
\]
whose norm is $a+\sqrt{1+a^2}=R(a)$; on the remaining vectors
it has diagonal entries of modulus one.
\end{proof}

Set $E_0=M_2$. Once $E_{j-1}$ is defined, let $E_j$ consist of
all $f\in C(X_j,\B(V_j))$ for which there exists $b\in E_{j-1}$
such that
\begin{equation}\label{eq:boundary}
 \begin{split}
 f(0,x)&=b(x)\otimes I_2,\\
 f(1,x)&=T_j(b(x)\otimes I_2)T_j^{-1}
                         \quad(x\in X_{j-1}).
 \end{split}
\end{equation}
The norm on $E_j$ is the uniform operator norm. The matrix
parameter $b$ is uniquely determined, and we write $\rho_j(f)=b$.

\begin{proposition}\label{basic}
The algebra $E_j$ is closed, unital and norm separable. The map
$\rho_j:E_j\to E_{j-1}$ is a contractive surjective homomorphism,
and
\begin{equation}\label{extension}
 0\longrightarrow J_j\longrightarrow E_j
       \xrightarrow{\rho_j}E_{j-1}\longrightarrow0,
 \qquad
 J_j=C_0((0,1)\times X_{j-1},M_{2^{j+1}})
\end{equation}
is an exact sequence of Banach algebras. The quotient norm on the
last term is
\begin{equation}\label{boundary-norm}
 \nu_j(b)=\max\left\{\norm b,
        \sup_{x\in X_{j-1}}
          \norm{T_j(b(x)\otimes I_2)T_j^{-1}}\right\},
 \qquad \norm b\le\nu_j(b)\le R(a)\norm b.
\end{equation}
\end{proposition}
\begin{proof}
The boundary equations are preserved by addition, multiplication
and uniform limits. More explicitly, uniform convergence of
$f_n\in E_j$ makes $\rho_j(f_n)$ Cauchy in $E_{j-1}$; its limit
provides the required boundary parameter. The constant identity
section belongs to $E_j$. Since the ambient space of continuous
matrix-valued functions on the compact metric space $X_j$ is
separable, so is $E_j$.

For $b\in E_{j-1}$, the section
\[
 f(t,x)=(1-t)(b(x)\otimes I_2)
                   +tT_j(b(x)\otimes I_2)T_j^{-1}
\]
belongs to $E_j$ and maps to $b$. It has norm at most $\nu_j(b)$.
Every other lift has norm at least $\nu_j(b)$ by evaluation on
the two faces. This proves surjectivity and the quotient-norm
formula. The upper bound in~\eqref{boundary-norm} follows from
Lemma~\ref{lem:local-upper}. The kernel consists exactly of the sections vanishing on
both outer boundary faces, giving the stated ideal $J_j$.
\end{proof}

In particular, the quotient in~\eqref{extension} is topologically
isomorphic to $E_{j-1}$ with its given norm. We will use the fact
that involutions pass through this quotient, without identifying
the two norms in~\eqref{boundary-norm}.

\subsection{A concrete representation}

Put
\[
 D_j=(\mathbb Q\cap[0,1])^j,\qquad
 \mathscr H_j=\bigoplus_{x\in D_j}V_j,
 \qquad \iota_j(f)=\bigoplus_{x\in D_j}f(x),
\]
with the one-point convention when $j=0$. Continuity and density
give
$\norm{\iota_j(f)}=\sup_{X_j}\norm{f(x)}$.
The same equality holds for matrices of sections, so $\iota_j$
is completely isometric. We identify $E_j$ with this image when
writing $s(E_j)$. In particular,
\[
            E_j\subseteq\prod_{x\in D_j}M_{2^{j+1}},
\]
and every $\mathscr H_j$ is separable.

\subsection{Individual similarities}

For $1\le i\le j$, put
\[
 N_i^{(j)}=I_2^{\otimes(i-1)}\otimes v\otimes v
                           \otimes I_2^{\otimes(j-i)}.
\]
These matrices commute. Terms with disjoint supports commute,
and the product of adjacent terms is zero in both orders because
$v^2=0$ on their common tensor factor. This observation will be
used when computing the central fibres.

For the individual similarities, let $U_0=I_2$ and define
\begin{equation}\label{eq:gauge}
 \begin{split}
 r_t&=\sqrt{1+a^2t^2},\\
 L_j(t)&=r_t^{-1/2}
       (I_{2^j}\otimes\operatorname{diag}(1,r_t))
                          (I-atN_j^{(j)}),\\
 U_j(t,x)&=(U_{j-1}(x)\otimes I_2)L_j(t).
 \end{split}
\end{equation}
The matrix $L_j(t)$ is the balanced amplification of $W_{at}$.
Lemma~\ref{lem:local-upper} gives
\[
 \norm{L_j(t)}=\norm{L_j(t)^{-1}}=\sqrt{R(at)}\le\sqrt{R(a)}.
\]
Thus $U_j$ is a continuous invertible field with
\begin{equation}\label{crude-s}
           \norm{U_j},\ \norm{U_j^{-1}}\le R(a)^{j/2}.
\end{equation}
At the outer boundary,
\begin{equation}\label{gauge-boundary}
 L_j(0)=I,\qquad
 L_j(1)T_j=r_a^{-1/2}
                   (I_{2^j}\otimes\operatorname{diag}(1,r_a)).
\end{equation}
The last expression commutes with every $b\otimes I_2$.

Define $B_0=M_2$ and let $B_j$ be the algebra of continuous
sections satisfying
\[
          g(0,x)=g(1,x)=c(x)\otimes I_2\quad(c\in B_{j-1}).
\]
These are closed selfadjoint algebras. Equations
\eqref{eq:boundary} and~\eqref{gauge-boundary} show inductively that
\begin{equation}\label{gauge-onto}
                            U_jE_jU_j^{-1}=B_j.
\end{equation}
Indeed both transformed boundary values have parameter
$U_{j-1}bU_{j-1}^{-1}$. Conversely, applying $U_j^{-1}$ to a
section in $B_j$ gives the boundary parameter
$U_{j-1}^{-1}cU_{j-1}\in E_{j-1}$ and exactly the two equations
in~\eqref{eq:boundary}. This also proves surjectivity.
Restricting $U_j$ to $D_j$ gives a similarity on $\mathscr H_j$.
By~\eqref{crude-s},
\begin{equation}\label{stage-upper}
                              s(E_j)\le R(a)^j.
\end{equation}

The corresponding $C^*$-extension is
\[
 0\longrightarrow C_0((0,1)\times X_{j-1},M_{2^{j+1}})
 \longrightarrow B_j\longrightarrow B_{j-1}\longrightarrow0.
\]
The ideal is homogeneous of degree $2^{j+1}$. An irreducible
representation either annihilates this ideal and factors through
$B_{j-1}$, or restricts nontrivially to it and has dimension
$2^{j+1}$. All these possibilities occur. Induction gives exactly
the dimensions $2,4,\ldots,2^{j+1}$. In particular $B_j$ is
subhomogeneous and nuclear. Nuclearity also follows from the
displayed extensions and permanence under extensions. For $j\ge1$,
the ideal $J_j$ is infinite dimensional, so $E_j$ is infinite
dimensional as well.

\section{Central fibres and amenability}\label{sec:centre}
\subsection{The centre and the quotient norms}

Define $Y_0=\{*\}$ and a quotient map $p_j:X_j\to Y_j$
recursively. Every point $(t,x)$ with $0<t<1$ is a singleton class.
Two boundary points $(\epsilon,x),(\epsilon',x')$, with
$\epsilon,\epsilon'\in\{0,1\}$, are identified exactly when
$p_{j-1}(x)=p_{j-1}(x')$.

\begin{lemma}\label{lem:centre}
The space $Y_j$ is compact Hausdorff and its equivalence classes are
finite. The centre of $E_j$ is precisely $p_j^*C(Y_j)I$. For
$y\in Y_j$, the central quotient
\[
 (E_j)_y=E_j/\overline{I_yE_j},\qquad
 I_y=\{h\in C(Y_j):h(y)=0\},
\]
is isometrically the joint evaluation image over the entire class
$p_j^{-1}(y)$, with the maximum of its concrete matrix norms.
\end{lemma}
\begin{proof}
The equivalence relation on $X_j$ is the union of its diagonal and
the boundary relation induced by $p_{j-1}$. Both are closed, by
induction. A compact Hausdorff space modulo a closed equivalence
relation is compact Hausdorff. The class sizes are at most $2^j$.

Every evaluation on the dense outer interior
$(0,1)\times X_{j-1}$ is onto $M_{2^{j+1}}$. A central section
must therefore be scalar there, and then everywhere by continuity.
The boundary equations for scalar sections are exactly the
equivalence relation defining $Y_j$. Conversely, every scalar
pullback from $C(Y_j)$ satisfies those equations and is central.

The kernel of class restriction consists of sections vanishing on
the compact class $p_j^{-1}(y)$. Such a section is uniformly small
on a neighbourhood of that class. Central cutoffs which vanish at
$y$ and equal one off successively smaller neighbourhoods show that
this kernel is $\overline{I_yE_j}$.

For the norm, fix $f\in E_j$ and put
$c=\max_{x\in p_j^{-1}(y)}\norm{f(x)}$. For $\eta>0$, continuity
gives an open neighbourhood $U$ of the class on which
$\norm{f(x)}<c+\eta$. Since $p_j$ is closed, there is an open
$V\ni y$ with $p_j^{-1}(V)\subset U$. Choose $h\in C(Y_j)$ with
$0\le h\le1$, $h(y)=1$, and support contained in $V$. Then
$(h\circ p_j)f$ represents the same quotient element and has norm
at most $c+\eta$. The reverse inequality is contractivity of class
restriction. Let $\eta\downarrow0$.
\end{proof}

The quotient fibre norm functions are upper semicontinuous. This
is the regularity used below, including at points where the matrix
dimension changes.

\begin{lemma}\label{lem:fibre-bound}
For every $j$ and $y\in Y_j$,
\[
 \AM((E_j)_y)\le R(a)^2.
\]
Indeed, every finite joint evaluation image of $E_j$ has a
selfadjointizing similarity of cost at most $R(a)$.
\end{lemma}
\begin{proof}
Each class has a uniquely determined integer $m\in\{0,\ldots,j\}$.
If $m>0$, the coordinates $(u_m,\ldots,u_1)$ are fixed with
$0<u_m<1$, and all coordinates $u_{m+1},\ldots,u_j$ vary
independently over $\{0,1\}$. If $m=0$, all coordinates vary
over the endpoints. Full evaluation at level $m$, and the
surjectivity of the boundary maps above it, supply an arbitrary
parameter $b\in M_{2^{m+1}}$.

The class representations conjugate $b\otimes I$ by products
of the commuting $T_i$ corresponding to endpoint coordinates
equal to one. In these products, a matrix $T_i$ from an earlier
stage acts on $V_j$ as $T_i\otimes I_{2^{j-i}}$.

For $i\ge m+2$, the operator $T_i$ acts entirely on multiplicity
factors. It commutes both with $b\otimes I$ and with $T_{m+1}$.
All these later conjugations cancel. If $m<j$, the class therefore
has only two representation types, with arbitrary repetitions:
\[
 b\longmapsto b\otimes I_2,
 \qquad b\longmapsto T_{m+1}(b\otimes I_2)T_{m+1}^{-1}.
\]
If $m=j$, there is only the untwisted full matrix representation.
Thus the quotient fibre norm, in the former case, is
\[
 \nu_y(b)=\max\{\norm b,
       \norm{T_{m+1}(b\otimes I_2)T_{m+1}^{-1}}\}.
\]
The twisted parameter map is an amplification of the map in
Lemma~\ref{lem:local-upper}. It follows that
\[
 \norm b\le\nu_y(b)\le R(a)\norm b.
\]
The parameterization $M_{2^{m+1}}\to(E_j)_y$ has norm at most
$R(a)$. Transporting the norm-one diagonal from~\eqref{matrix-diag}
therefore gives an exact diagonal of norm at most $R(a)^2$.

For the similarity assertion, use the appropriate amplification
of $W_a$ on each twisted copy and the identity on each untwisted
copy. They implement the same ordinary adjoint on the parameter
matrix algebra. Balance each implementer so that its norm and
inverse norm are at most $\sqrt{R(a)}$, and take their direct sum.

For a finite set of evaluations, group the points by their
central classes. Continuous scalar functions on $Y_j$ separate
the finitely many distinct classes. Multiplying lifts by these
central functions shows that the matrix parameters belonging to
different classes can be chosen independently. The finite joint
image is therefore a direct sum of the indicated representation
types, and the same balanced implementers give the bound $R(a)$. \end{proof}

\subsection{A central-fibre formula}\label{sec:central-AM}

We now pass from the fibre estimates to the amenability constant
of the whole algebra. The required tensor result is the
compact-base case of Paravicini's Theorem~1.2 and
Proposition~1.5~\cite{Par08}: the ordinary balanced projective
tensor product of locally $C(Y)$-convex modules is normed by its
fibres, which are the projective tensor products of the original
fibres. Appendix~\ref{app:tensor} includes a proof, together with
the single-module norming and upper semicontinuity facts.

\begin{theorem}[Exact central-fibre formula]\label{thm:central-AM}
Let $Y$ be compact Hausdorff and let $A$ be a unital Banach algebra
with a unital contractive central homomorphism $C(Y)\to A$.
Suppose $A$ is locally $C(Y)$-convex: whenever $f,g\ge0$ and
$f+g\le1$ in $C(Y)$,
\[
 \|fa+gb\|\le\max\{\|a\|,\|b\|\}.
\]
Put $I_y=\{f\in C(Y):f(y)=0\}$ and
$A_y=A/\overline{I_yA}$, with its quotient norm.  Then
\[
             \operatorname{AM}(A)=\sup_{y\in Y}\operatorname{AM}(A_y),
\]
with the value $+\infty$ permitted.
\end{theorem}

\begin{proof}
Write $M=\sup_y\operatorname{AM}(A_y)$ and suppose $M<\infty$.
The reverse inequality follows from the contractive quotient maps.
Let $T=A\widehat\otimes_\pi A$ and let $J$ be the closed span of
\[
 (fa)\otimes b-a\otimes(fb),\qquad f\in C(Y),\ a,b\in A.
\]
Let $P=T/J$ and $q:T\to P$ be the quotient.  This is an $A$-bimodule
quotient because $C(Y)$ acts centrally.  The multiplication map
factors as $\pi=\pi_Pq$ with $\|\pi_P\|\le1$.
By Lemma~\ref{tensor-fibres} in Appendix~\ref{app:tensor},
\[
 P_y\cong A_y\widehat\otimes_\pi A_y\quad\text{isometrically},
 \qquad \|u\|_P=\sup_y\|u_y\|_\pi.
\]
Lemma~\ref{module-fibres} gives upper semicontinuity of
$y\mapsto\|u_y\|$ for every $u\in P$, as well as the norming
identity $\|a\|=\sup_y\|a_y\|$ for $A$. The evaluation
$P\to P_y$ is a metric quotient.

Fix finite $F\subset A$ and $\varepsilon>0$.  For each $y$, select
$d_y\in A_y\widehat\otimes_\pi A_y$ such that
\[
 \|d_y\|\le M+\varepsilon,\qquad
 \|a_y d_y-d_y a_y\|<\varepsilon\ (a\in F),\qquad
 \|\pi(d_y)-1_y\|<\varepsilon.
\]
Choose $u^{(y)}\in P$ mapping to $d_y$ and satisfying
$\|u^{(y)}\|\le M+2\varepsilon$.  Upper semicontinuity gives a
neighbourhood $V_y$ on which all these commutator and multiplication
errors are less than $2\varepsilon$.  Choose a finite subcover
$V_{y_1},\ldots,V_{y_n}$ and a subordinate partition of unity
$h_1,\ldots,h_n$.  Set
\[
                       u=\sum_i h_i u^{(y_i)}\in P.
\]
At each fibre this is a convex combination.  Consequently
\[
 \|u\|\le M+2\varepsilon,\qquad
 \|a u-u a\|<2\varepsilon\ (a\in F),\qquad
 \|\pi_P(u)-1\|<2\varepsilon.
\]
Thus the bound is independent of the size of the cover and of
the number of sets meeting at a point.

Choose $m\in T$ with $q(m)=u$ and
$\|m\|\le M+3\varepsilon$.  For every $a\in F$, select $j_a\in J$
such that
\[
                  \|a m-m a-j_a\|<3\varepsilon.
\]
We now remove these balancing errors without increasing the norm.

There is an approximate diagonal $(z_\lambda)$ for $C(Y)$ with
$\|z_\lambda\|_\pi\le1$ and $\pi(z_\lambda)=1$ exactly.  One direct
construction uses the abelian group of unitary functions: averages
of $u\otimes u^{-1}$ over finite rectangular sets of powers of
finitely many commuting unitary functions have norm at most one,
product one, and arbitrarily small centrality errors for prescribed
finitely many unitaries.  Every continuous scalar function is a
linear combination of four unitaries, so the net over finite sets
gives the asserted approximate diagonal.
Explicitly, for unitary functions $u_1,\ldots,u_k$, put
\[
 z_{N,U}=N^{-k}\sum_{0\le r_1,\ldots,r_k<N}
       u_1^{r_1}\cdots u_k^{r_k}\otimes
       u_1^{-r_1}\cdots u_k^{-r_k}.
\]
Telescoping in the $\ell$th exponent gives
$\|u_\ell\cdot z_{N,U}-z_{N,U}\cdot u_\ell\|\le2/N$.
For a selfadjoint contraction $h$, the function
$h+i(1-h^2)^{1/2}$ is unitary and has real part $h$; applying this
to the real and imaginary parts proves the four-unitary assertion.

For $z=\sum_k f_k\otimes g_k$, define
\[
 R_z(a\otimes b)=\sum_k(f_ka)\otimes(bg_k).
\]
The definition extends to $z\in C(Y)\widehat\otimes_\pi C(Y)$ and
$T$, with $\|R_z\|\le\|z\|_\pi$.  Centrality of $C(Y)$ makes $R_z$
an $A$-bimodule map.  Moreover,
\[
 \pi R_z(m)=\pi(z)\pi(m).
\]
For every fixed $j\in J$, $\|R_{z_\lambda}(j)\|\to0$.
Indeed, on a generating relation this follows from
\[
 R_z\bigl((fa)\otimes b-a\otimes(fb)\bigr)
  =\Theta_{a,b}(f\cdot z-z\cdot f),
\quad
 \Theta_{a,b}(r\otimes s)=(ra)\otimes(bs),
\]
where $\|\Theta_{a,b}\|\le\|a\|\|b\|$; then use density and the
uniform bound $\|R_{z_\lambda}\|\le1$.

Choose $\lambda$ so $\|R_{z_\lambda}(j_a)\|<\varepsilon$ for
all $a\in F$, and put $n=R_{z_\lambda}(m)$.  We have
\[
 \|n\|\le M+3\varepsilon,\qquad
 \|a n-n a\|<4\varepsilon\ (a\in F),\qquad
 \|\pi(n)-1\|<2\varepsilon.
\]
Letting $F$ increase and $\varepsilon$ decrease proves
$\operatorname{AM}(A)\le M$.
\end{proof}

The action of $C(Y_j)$ on $E_j$ satisfies the local convexity
hypothesis: pointwise, a nonnegative scalar convex combination of
two matrices has norm at most the maximum of their two section
norms. Lemmas~\ref{lem:centre} and~\ref{lem:fibre-bound}, followed
by Theorem~\ref{thm:central-AM}, therefore give
\begin{equation}\label{eq:uniform-AM}
 \AM(E_j)=\sup_{y\in Y_j}\AM((E_j)_y)\le R(a)^2
 \quad\text{for every }j.
\end{equation}
The tensors supplied by the theorem belong to the ordinary
projective tensor product $E_j\pten E_j$. The estimate therefore
controls Banach-algebra amenability with the original operator norm.
\section{Lower bounds against every similarity}\label{sec:lower}

Recall $T_a=I_4+a v\otimes v$, and put
\[
 \sigma_a(c)=T_a(c\otimes I_2)T_a^{-1},\qquad
 \mathcal S_a=\sigma_a(M_2)\subseteq M_4.
\]

\begin{theorem}\label{thm:adjacent-global-lower}
For $j\ge2$,
\[
                 s(E_j)\ge R(a)s(E_{j-2}),
\]
and $s(E_1)\ge R(a)$. Consequently
\begin{equation}\label{global-lower}
                        s(E_j)\ge R(a)^{\lceil j/2\rceil}.
\end{equation}
\end{theorem}

We first show that the local cost is exactly $R(a)$. We then
pass from an arbitrary global similarity to positive metrics on
the boundary quotients and apply this local estimate to a tensor
factor of a limiting metric.

\subsection{The exact local similarity cost}

We use one elementary property of the geometric mean of positive
definite matrices. For $A,B>0$, put
\[
 A\mathbin{\#}B
    =A^{1/2}(A^{-1/2}BA^{-1/2})^{1/2}A^{1/2}.
\]
It is the unique positive solution $X$ of $XA^{-1}X=B$.
Substitution and uniqueness show that the mean is symmetric,
commutes with congruence by an invertible matrix, and satisfies
\[
 \begin{split}
 (A\mathbin{\#}B)^{-1}&=A^{-1}\mathbin{\#}B^{-1},\\
 (A_1\otimes A_2)\mathbin{\#}(B_1\otimes B_2)
    &=(A_1\mathbin{\#}B_1)\otimes(A_2\mathbin{\#}B_2).
 \end{split}
\]
It also preserves common order intervals:
\begin{equation}\label{mean-interval}
 mI\le A,B\le MI
       \quad\Longrightarrow\quad mI\le A\mathbin{\#}B\le MI.
\end{equation}
To see this, the block matrix
$\left(\begin{smallmatrix}A&X\\X&B\end{smallmatrix}\right)$
is positive because its Schur complement is zero. Testing on
$(\xi,-\xi)$ gives $X\le(A+B)/2\le MI$. Apply the same
upper bound to $X^{-1}=A^{-1}\mathbin{\#}B^{-1}$ to obtain
$X\ge mI$.

\begin{lemma}\label{lem:local-exact}
The algebra $\mathcal S_a$ has similarity cost $R(a)$. In
particular, for all positive definite $B,P\in M_2$,
\begin{equation}\label{tail-cost}
 \cond\bigl(T_a^{-*}(B\otimes P)T_a^{-1}\bigr)\ge R(a)^2.
\end{equation}
\end{lemma}
\begin{proof}
Let $S$ selfadjointize $\mathcal S_a$ and put $H=S^*S$.
The transported involution on its parameter algebra $M_2$ has
the form $c^\sharp=B^{-1}c^*B$ for some $B>0$. Indeed, the
selfadjoint image is $*$-isomorphic to $M_2$, and after such an
identification its parameter map is an inner automorphism.
The identity
\[
             \sigma_a(c)^*H=H\sigma_a(B^{-1}c^*B)
\]
shows that $T_a^*HT_a(B^{-1}\otimes I_2)$ commutes with
$M_2\otimes I_2$. Hence
\[
                       H=T_a^{-*}(B\otimes P)T_a^{-1}
\]
for some $P>0$. Conversely every matrix of this form implements
a $C^*$-involution on $\mathcal S_a$.

Put $z=\operatorname{diag}(1,-1)$ and $g=z\otimes z$.
The selfadjoint unitary $g$ commutes with $T_a$. If
$mI\le H\le MI$, then $gHg$ has the same bounds, and
\eqref{mean-interval} gives
\[
                 mI\le K:=H\mathbin{\#}(gHg)\le MI.
\]
The congruence and tensor identities yield
\[
 \begin{split}
 K&=T_a^{-*}(B_0\otimes P_0)T_a^{-1},\\
 B_0&=B\mathbin{\#}(zBz),\qquad
 P_0=P\mathbin{\#}(zPz).
 \end{split}
\]
Symmetry of the mean gives $zB_0z=B_0$. Therefore
\[
 S_0=(B_0^{1/2}\otimes P_0^{1/2})T_a^{-1}
 \quad\hbox{satisfies}\quad
 S_0\sigma_a(z)S_0^{-1}=z\otimes I_2.
\]
Since $S_0^*S_0=K$, taking $m$ and $M$ to be the extreme
eigenvalues of $H$ gives $\cond(S_0)\le\cond(S)$. Lemma
\ref{lem:local-upper} computed $\norm{\sigma_a(z)}=R(a)$.
Consequently
\[
                 R(a)\le\cond(S_0)\le\cond(S).
\]
The similarity $W_a$ in that lemma attains the bound. Since
every positive matrix in~\eqref{tail-cost} supplies such a
similarity by taking its square root, that estimate follows too.
\end{proof}

\subsection{Metrics for a fixed transported involution}

The boundary map $\rho_j:E_j\to E_{j-1}$ is a continuous surjective
homomorphism. Surjectivity follows, for example, by linear
interpolation of the two required boundary values. Its kernel is a
closed two-sided ideal. Therefore every involution obtained by a
$C^*$-model of $E_j$ induces an involution on $E_{j-1}$, and
successively on every earlier stage. This uses the fact that every
closed two-sided ideal of a $C^*$-algebra is selfadjoint.

For $r\ge1$, write
\[
 \Omega_r=(0,1)\times[0,1]^{r-1}.
\]
Evaluation of $E_r$ at every $x\in\Omega_r$ is the full matrix algebra
$M_{2^{r+1}}$, since arbitrary matrix values can be supplied by
sections supported away from the two outer boundary faces.
Set $\Omega_0=\{*\}$, with the single full representation of $M_2$.

Fix an involution $\sharp$ on $E_r$ coming from a $C^*$-model.
At a full point $x$, its induced matrix involution has the form
\[
 b^{\sharp_x}=h_r(x)^{-1}b^*h_r(x),
 \qquad h_r(x)>0.
\]
The positive metric $h_r(x)$ is unique up to a positive scalar.
Normalize it, when needed, by $\operatorname{Tr}h_r(x)=1$.
Every evaluation kernel is preserved by $\sharp$: its image
under the fixed model is a closed two-sided ideal of a $C^*$-algebra,
and hence is selfadjoint. The induced quotient is therefore a
$C^*$-model of the full matrix algebra. After a $*$-identification
of that model with $M_n$, the model isomorphism is inner, say
$b\mapsto PbP^{-1}$. Its transported involution has the displayed
form with $h=P^*P$. If two positive metrics implement the same
involution, their quotient commutes with every matrix; they are
therefore positive scalar multiples of one another.

\begin{lemma}\label{metric-extension}
Let $X$ be a compact metric space, let $A\subseteq C(X,M_n)$,
and let $\sharp:A\to A$ be an involution. Suppose a dense set
$D\subseteq X$ carries positive matrices $h_x$ with
\[
 \alpha I\le h_x\le\beta I,
 \qquad f(x)^*h_x=h_xf^\sharp(x)\quad(f\in A),
\]
where $0<\alpha\le\beta$. Then every point of $X$ carries
such a matrix, with the same bounds.
\end{lemma}
\begin{proof}
For $y\in X$, choose $x_k\in D$ tending to $y$. The fixed
finite-dimensional order interval $[\alpha I,\beta I]$ is
compact, so a subsequence of $h_{x_k}$ converges to a positive
matrix $h_y$ in that interval. For every $f\in A$, continuity
of $f$ and $f^\sharp$ passes the intertwining equation to the
limit. The subsequence is chosen for matrix convergence and
therefore works for all these equations.
\end{proof}

\begin{lemma}\label{lem:full-metric-cost}
Let $k_\sharp(E_r)$ denote the infimum of the costs of
similarities implementing this specified involution. Then
\[
 k_\sharp(E_r)=\sup_{x\in\Omega_r}\sqrt{\operatorname{cond}(h_r(x))}.
\]
In particular, a bound on the full-interior metric condition numbers
extends to an implementing metric on all boundary evaluations
without increasing the bound.
\end{lemma}
\begin{proof}
Let $S$ implement the specified involution in the countable
evaluation representation, and put $K=\cond(S)$. Rescale it so
that $I\le S^*S\le K^2I$. Compressing $S^*S$ to an evaluation
summand gives a positive matrix $h_x$ with the same bounds and
\[
                         f(x)^*h_x=h_xf^\sharp(x).
\]
Off-diagonal blocks of $S^*S$ do not enter this equation because
$f$ and $f^\sharp$ act block diagonally. Lemma
\ref{metric-extension} supplies these metrics at every omitted
evaluation as well. At a full point, $h_x$ is a positive scalar
multiple of $h_r(x)$, so $\cond(h_r(x))\le K^2$. This proves
the lower bound for $k_\sharp(E_r)$.

Conversely, suppose the displayed supremum is at most $L$.
Normalize the full-point metrics so that
$I\le h_r(x)\le L^2I$. Since the full points are dense,
Lemma~\ref{metric-extension} extends these bounds and equations
to every point. Restrict to $D_r$ and take the block-diagonal
operator with blocks $h_x^{1/2}$. It has condition number at
most $L$ and implements the specified involution. Its image
is selfadjoint because $f^\sharp\in E_r$ was fixed in advance;
continuity of the chosen metric field is not required.
\end{proof}

\begin{corollary}\label{cor:involution-norm}
For a fixed $C^*$-type involution $\sharp$ on $E_r$, one has
\[
 \|\sharp\|=\sup_{x\in\Omega_r}\cond(h_r(x)),
 \qquad k_\sharp(E_r)=\sqrt{\|\sharp\|},
\]
where $k_\sharp$ is the least spatial cost implementing that same
involution. In particular, if $\delta:E_r\to D$ is any Banach-algebra
isomorphism onto a $C^*$-algebra, then
\[
 s(E_r)^2\le\|\delta\|\,\|\delta^{-1}\|.
\]
\end{corollary}
\begin{proof}
The case $r=0$ is immediate; suppose $r\ge1$.
Full interior evaluation is a metric quotient onto the ordinary
matrix norm: lift $b\in M_{2^{r+1}}$ as $f(u_r,x)=\chi(u_r)b$,
where $\chi$ is supported in $(0,1)$, takes the value one at the
chosen coordinate, and has norm one. Thus the induced quotient
involution has norm at most $\|\sharp\|$. Its norm is
$\cond(h_r(x))$, since the norm of an inner automorphism of a full
matrix algebra is the condition number of its implementer.
Conversely, full points are dense, and $f$ and $f^\sharp$ are
continuous. Their pointwise norm comparison gives
$\|\sharp\|\le\sup_{\Omega_r}\cond(h_r(x))$. Apply
Lemma~\ref{lem:full-metric-cost}. The last assertion follows from
$\sharp=\delta^{-1}\circ *\circ\delta$ and
$\|\sharp\|\le\|\delta^{-1}\|\|\delta\|$.
\end{proof}

For positive invertible $A\in M_n$ and
$h\in M_n\otimes M_m$, we also use the metric factorization
\[
 (b^*\otimes I)h
 =h(A^{-1}b^*A\otimes I)\quad(b\in M_n),\ h>0
 \quad\Longleftrightarrow\quad
 h=A\otimes Q\quad\text{for some }Q>0.
\]
Indeed, $h(A^{-1}\otimes I)$ belongs to the commutant
$I_n\otimes M_m$; positivity then gives a positive $Q$.

\subsection{Proof of the global recurrence}

\begin{proof}[Proof of Theorem~\ref{thm:adjacent-global-lower}]
Fix a selfadjointizing similarity $S$ for $E_j$, and put
$K=\cond(S)$. Let $\sharp_j$ be its transported involution and
$\sharp_r$ the induced involutions on the earlier boundary
quotients. Normalize $I\le S^*S\le K^2I$. Compression and
Lemma~\ref{metric-extension} give positive metrics with these
same bounds at every evaluation.

Suppose $j\ge2$. Fix $x\in\Omega_{j-2}$, with the one-point
convention for $j=2$, and let $0<t<1$. The point $(t,x)$ is
a full evaluation of $E_{j-1}$. Write $h(t,x)$ for the
trace-one positive metric of $\sharp_{j-1}$ there. The metric
at the twisted face $(1,t,x)$ of $E_j$ has the form
\begin{equation}\label{metric-order}
 h_1(t,x)=T_j^{-*}(h(t,x)\otimes P(t,x))T_j^{-1},
 \qquad I\le h_1(t,x)\le K^2I,
\end{equation}
where $P(t,x)>0$. This follows from the commutant factorization
above, since this face induces the fixed involution
$\sharp_{j-1}$ on its parameter algebra.

We need positive limits as $t\downarrow0$. Conjugating
\eqref{metric-order} gives
\[
 \norm{T_j^{-1}}^{-2}I
 \le h(t,x)\otimes P(t,x)
 \le K^2\norm{T_j}^2I.
\]
These are fixed order bounds at this stage. Taking the matrix
trace in the first factor and using $\Tr h(t,x)=1$ bounds
$P(t,x)$ above and below away from zero. The tensor bounds
then do the same for $h(t,x)$. Thus, along a subsequence,
\[
             h(t,x)\longrightarrow h_\infty>0,
             \qquad P(t,x)\longrightarrow P_\infty>0.
\]

For $b\in E_{j-2}$ choose a lift $f\in E_{j-1}$ with
$\rho_{j-1}(f)=b$. Compatibility of the quotient involutions
gives
\[
 f(0,x)=b(x)\otimes I_2,
 \qquad f^{\sharp_{j-1}}(0,x)=b^{\sharp_{j-2}}(x)\otimes I_2.
\]
Take the limit in the intertwining equation at $(t,x)$.
Since evaluation of $E_{j-2}$ at $x$ is full, the commutant
factorization gives
\[
                        h_\infty=h_{j-2}(x)\otimes B
\]
for some $B>0$. The metric $h_{j-2}(x)$ belongs to the already
fixed involution $\sharp_{j-2}$ and is unique up to scalar.
Subsequence dependence can change $B$ but cannot change the
condition number of $h_{j-2}(x)$.

Now $T_j=I_{2^{j-1}}\otimes T_a$. The limiting twisted-face
metric therefore factors as
\[
 h_1^\infty=h_{j-2}(x)\otimes
              \bigl[T_a^{-*}(B\otimes P_\infty)T_a^{-1}\bigr].
\]
It remains between $I$ and $K^2I$. Positive tensor-product
condition numbers multiply, and Lemma~\ref{lem:local-exact}
gives
\[
                  K^2\ge\cond(h_{j-2}(x))R(a)^2.
\]
Take the supremum over $x\in\Omega_{j-2}$ and apply
Lemma~\ref{lem:full-metric-cost}. The fixed induced involution
on $E_{j-2}$ has an implementer of cost at most $K/R(a)$.
Hence $s(E_{j-2})\le K/R(a)$, and taking the infimum over $S$
proves the recurrence.

For $j=1$, evaluation at the endpoint one has image
$\mathcal S_a$. Compressing the global metric to that summand
implements the quotient involution at cost at most $K$.
Lemma~\ref{lem:local-exact} gives $K\ge R(a)$, so
$s(E_1)\ge R(a)$. Since $s(E_0)=1$, induction proves
\eqref{global-lower}.
\end{proof}

\section{The counterexample}\label{finish}

\begin{proof}[Proof of Theorem~\ref{quant}]
Proposition~\ref{basic} and the discussion following
\eqref{gauge-onto} give the algebraic, separability and individual
similarity assertions. They also identify all irreducible
dimensions. Lemma~\ref{lem:fibre-bound} gives the uniform
similarity estimate for finite joint evaluation images.
Equation~\eqref{eq:uniform-AM} proves the amenability bound.
Theorem~\ref{thm:adjacent-global-lower} gives the lower similarity
bound, and~\eqref{stage-upper} gives the upper bound. They agree
when $j=1$. The representation used throughout is the countable
dense evaluation representation on $\mathscr H_j$.
\end{proof}

Fix $a>0$, and form
\begin{equation}\label{big-sum}
 \A_a=\bigoplus_{j\ge1}^{c_0}E_j(a)
 \subseteq\B\!\left(\bigoplus_{j\ge1}\mathscr H_j\right).
\end{equation}
The Hilbert space in~\eqref{big-sum} is separable. The algebra is
norm separable because finite sequences chosen from countable
dense subsets of the summands form a countable dense subset.
Proposition~\ref{sum} and Theorem~\ref{quant} give
\begin{equation}\label{sum-cost}
             \AM(\A_a)\le R(a)^2,
             \qquad s(\A_a)=\infty.
\end{equation}
The general reduction in Corollary~\ref{counterexample-reduction}
already excludes a $C^*$-model. For this construction, the fixed
involution estimate gives the following direct argument.

\begin{proposition}\label{no-model}
The algebra $\A_a$ is not Banach-algebra isomorphic to a
$C^*$-algebra.
\end{proposition}
\begin{proof}
Suppose $\delta:\A_a\to D$ were such an isomorphism. The
transported involution
\[
              x^\sharp=\delta^{-1}(\delta(x)^*)
\]
is bounded, with
$\norm\sharp\le\norm{\delta^{-1}}\norm\delta$.
Every coordinate ideal $E_j\subset\A_a$ is closed and two-sided.
Its image under $\delta$ is a closed two-sided ideal of $D$, hence
is a $C^*$-algebra with the inherited involution. Therefore
$\sharp$ preserves each $E_j$, and its restriction $\sharp_j$
is an involution arising from a $C^*$-model of $E_j$. We have
$\norm{\sharp_j}\le\norm\sharp$ for every $j$.

Corollary~\ref{cor:involution-norm} now gives
\[
        s(E_j)\le k_{\sharp_j}(E_j)
                  =\sqrt{\norm{\sharp_j}}
                  \le\sqrt{\norm\sharp}\quad(j\ge1).
\]
This contradicts Theorem~\ref{quant}.
\end{proof}

The unitization is taken in the displayed representation. Thus
\[
                  \A_a^+=\C I+\A_a.
\]
It is a closed unital operator algebra. One can also see closedness
directly in the matrix product: its elements are the sequences
$\lambda I_{\mathscr H_j}+b_j$ with $\norm{b_j}\to0$, and the
scalar $\lambda$ is uniquely determined by the tail.

\begin{proposition}\label{unitization}
The algebra $\A_a^+$ is norm separable and satisfies
$\AM(\A_a^+)\le R(a)^2$. It is not Banach-algebra isomorphic to
a $C^*$-algebra.
\end{proposition}
\begin{proof}
For $N\ge1$, let $F_N$ consist of the elements with arbitrary
first $N$ coordinates in $E_1,\ldots,E_N$ and a common scalar
tail. Then $F_N$ is a unital subalgebra and is isometrically
isomorphic to
\[
 E_1\oplus_\infty\cdots\oplus_\infty E_N\oplus_\infty\C.
\]
The finite version of Proposition~\ref{sum} gives
$\AM(F_N)\le R(a)^2$. These subalgebras are increasing and their
union is dense in $\A_a^+$. For any bound $B>R(a)^2$, any finite
subset of $\A_a^+$ can first be approximated in one $F_N$, and a
tensor in an approximate diagonal for $F_N$ then satisfies the
required diagonal relations in $\A_a^+$ with arbitrarily small
errors. The inclusions induce contractive maps on projective
tensor products. Hence $\AM(\A_a^+)\le B$, and we let
$B\downarrow R(a)^2$.

The ideal $\A_a$ is closed and two-sided in $\A_a^+$. Any
$C^*$-model of $\A_a^+$ would carry it onto a closed two-sided
ideal of a $C^*$-algebra, and would restrict to a $C^*$-model of
$\A_a$. This contradicts Proposition~\ref{no-model}. Norm
separability follows from that of $\A_a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Given $\varepsilon>0$, put
\[
       a=\frac{\varepsilon}{2\sqrt{1+\varepsilon}},
       \qquad \A=\A_a^+.
\]
Then $R(a)=\sqrt{1+\varepsilon}$. Proposition
\ref{unitization} gives the amenability bound and the absence of
a $C^*$-model. Its Hilbert space is separable. The representation
in~\eqref{big-sum}, including the scalar identity, is the direct
sum of matrix evaluations indexed by the countable set of pairs
$(j,x)$, $x\in D_j$. It is completely isometric. Enumerating
these pairs gives the required realization in
$\prod_{n\ge1}M_{r_n}$. Finally $\AM(\A)>1$: equality would
make $\A$ selfadjoint by Proposition~\ref{one-rigidity},
contradicting Proposition~\ref{unitization}.
\end{proof}

\begin{corollary}\label{unbounded}
For every $C>1$ and $L>0$, there is a unital norm-separable
operator algebra $E\subset C([0,1]^j,M_{2^{j+1}})$, for some
finite $j$, which is similar to a nuclear $C^*$-algebra and
satisfies
\[
                     \AM(E)\le C,
                     \qquad s(E)>L.
\]
Moreover, every Banach-algebra isomorphism $\delta$ from this
$E$ onto any $C^*$-algebra satisfies
$\norm\delta\norm{\delta^{-1}}>L^2$.
\end{corollary}
\begin{proof}
Choose $a>0$ with $R(a)^2\le C$ and then $j$ so large that
$R(a)^{\lceil j/2\rceil}>L$. The first assertions follow from
Theorem~\ref{quant}. The isomorphism estimate follows from
Corollary~\ref{cor:involution-norm}.
\end{proof}

\begin{remark}
Each fixed $E_j$ has bounded matrix degree, while the number of
distinct irreducible dimensions grows with $j$. The largest
degree is realized by full matrix quotients on the outer interior
of $[0,1]^j$. Thus the increasing matrix sizes reflect increasing
algebraic complexity. At the same time, every finite joint
evaluation image has a similarity bound independent of $j$.
The obstruction detected by Theorem~\ref{thm:adjacent-global-lower}
is the compatibility of one involution with the original space
of continuous sections and with all the boundary quotient maps.
\end{remark}

\appendix
\section{Fibre norms and the balanced projective tensor product}
\label{app:tensor}

We give a proof of the compact unital case of the tensor result
in~\cite[Theorem~1.2 and Proposition~1.5]{Par08}, including the
module norming facts needed in Theorem~\ref{thm:central-AM}.

Let $Y$ be compact Hausdorff. All module actions below are unital and
contractive. Write
\[
 I_y=\{g\in C(Y):g(y)=0\},\qquad
 E_y=E/\overline{\operatorname{span}(I_yE)}.
\]
Local $C(Y)$-convexity means
\[
 \|ge+hf\|\le\max\{\|e\|,\|f\|\}
 \quad(g,h\ge0,\ g+h\le1).
\]

\begin{lemma}\label{module-fibres}
For every unital contractive Banach $C(Y)$-module $E$ and every $e\in E$,
the function $y\mapsto\|e_y\|$ is upper semicontinuous. If $E$ is locally
$C(Y)$-convex, then
\[
 \|e\|=\sup_y\|e_y\|.
\]
\end{lemma}
\begin{proof}
Binary local convexity implies its finite version:
\begin{equation}\label{module-finite}
 \left\|\sum_{i=1}^n g_i e_i\right\|\le\max_i\|e_i\|
 \quad(g_i\ge0,\ \sum_i g_i\le1).
\end{equation}
Indeed, normalize $\|e_i\|\le1$, set $h=\sum_{i=2}^n g_i$, and put
$v_\varepsilon=\sum_{i=2}^n g_i(h+\varepsilon)^{-1}e_i$.
Induction gives $\|v_\varepsilon\|\le1$, and binary local convexity gives
$\|g_1e_1+hv_\varepsilon\|\le1$. The difference between this vector and
$\sum_i g_i e_i$ has norm at most $(n-1)\varepsilon$, proving \eqref{module-finite}.

For upper semicontinuity, fix $y_0$ and $\varepsilon>0$, and choose
\[
 r=\sum_{k=1}^m g_ke_k,\quad g_k(y_0)=0,\quad
 \|e-r\|<\|e_{y_0}\|+\varepsilon.
\]
This is possible by the quotient norm and density of finite sums in the
fibre kernel. Since $(g_ke_k)_y=g_k(y)(e_k)_y$,
\[
 \|e_y\|\le\|e-r\|+\sum_k|g_k(y)|\|e_k\|.
\]
The last sum tends to zero at $y_0$, proving upper semicontinuity.

Now assume local convexity and put $c=\sup_y\|e_y\|$. For each $y$, choose
$r^y=\sum_k g_k^y e_k^y$, with $g_k^y(y)=0$ and
$\|e-r^y\|<c+\varepsilon$. Choose an open neighborhood $W_y$ so small that
\[
 \sum_k\sup_{z\in W_y}|g_k^y(z)|\,\|e_k^y\|<\varepsilon.
\]
Choose $0\le\chi_y\le1$, supported in $W_y$ and equal to one on an open
neighborhood $U_y$ of $y$. Then
\[
 \|\chi_y e\|
 \le\|\chi_y(e-r^y)\|+
       \sum_k\|\chi_yg_k^y\|_\infty\|e_k^y\|
 <c+2\varepsilon.
\]
Choose finitely many $U_{y_i}$ covering $Y$ and a nonnegative continuous
partition of unity $h_i$ with $\operatorname{supp}h_i\subset U_{y_i}$.
Then $e=\sum_i h_i(\chi_{y_i}e)$, so \eqref{module-finite} gives
$\|e\|\le c+2\varepsilon$. Let $\varepsilon\downarrow0$.
The opposite inequality follows from contractivity of the fibre maps.
\end{proof}

\subsection*{The balanced tensor product}

\begin{lemma}\label{tensor-fibres}
Let $E,F$ be locally $C(Y)$-convex unital contractive Banach
$C(Y)$-modules. Put
\[
 T=E\widehat\otimes_\pi F,\qquad
 J=\overline{\operatorname{span}}\{
       (ge)\otimes f-e\otimes(gf):g\in C(Y),e\in E,f\in F\},
 \qquad P=T/J.
\]
The inherited action on $P$ is unital and contractive. Canonically,
\[
 P_y\cong E_y\widehat\otimes_\pi F_y
 \quad\hbox{isometrically},\qquad
 \|p\|_P=\sup_y\|p_y\|_\pi.
\]
Consequently $P$ is locally $C(Y)$-convex.
\end{lemma}
\begin{proof}
We first identify the fibres.
The quotient property of the ordinary projective tensor product gives
a metric quotient
$q_y^E\widehat\otimes q_y^F:T\to E_y\widehat\otimes_\pi F_y$
whose kernel is the closed span of $\overline{I_yE}\otimes F$ and
$E\otimes\overline{I_yF}$. This kernel is $\overline{J+I_yT}$:
subtract $g(y)$ in each balancing relation for one inclusion, and use
\[
 e\otimes(gf)=(ge)\otimes f-
       [(ge)\otimes f-e\otimes(gf)]\qquad(g\in I_y)
\]
for the other. Since $P_y=T/\overline{J+I_yT}$, the quotient norms agree.
No local convexity is used here.

We next prove the norm identity.
Only the upper bound needs proof. Fix a functional of norm at most one
on $P$, equivalently a balanced bilinear form
$\Phi:E\times F\to\mathbb C$ with $\|\Phi\|\le1$. Also write $\Phi(p)$
for the induced functional on $P$. For $e\in E,f\in F$,
\[
 \mu_{e,f}(g)=\Phi(ge,f)\qquad(g\in C(Y))
\]
is a complex Radon measure with $\|\mu_{e,f}\|\le\|e\|\|f\|$.

\emph{Gluing.}
Let $\|e_i\|,\|f_i\|\le1$, and let $K_1,\ldots,K_n$ be disjoint compact
sets. Choose $0\le\chi_i\le1$ with pairwise disjoint supports, each equal
to one on an open neighborhood $U_i$ of $K_i$.
By \eqref{module-finite}, $e=\sum_i\chi_i e_i$ and $f=\sum_i\chi_i f_i$ have norm at most one.
If $g$ is supported in $U_i$, balancing gives
\[
 \mu_{e,f}(g)=\Phi(ge_i,f)
 =\sum_k\Phi(\chi_kge_i,f_k)=\Phi(ge_i,f_i).
\]
The measures agree on $U_i$, so their variations agree on $K_i$.
Consequently
\begin{equation}\label{tensor-glue}
 \sum_i|\mu_{e_i,f_i}|(K_i)\le\|\mu_{e,f}\|\le1.
\end{equation}

\emph{One dominating measure.}
For finitely many positive Radon measures
$\lambda_i=|\mu_{e_i,f_i}|$, put $\lambda=\sum_i\lambda_i$, choose
Radon--Nikodym densities $a_i=d\lambda_i/d\lambda$, and define
$\lambda_{\mathcal F}=(\max_i a_i)\lambda$.
This is their lattice supremum. Partition $Y$ into Borel sets $B_i$
where $a_i$ attains the maximum, assigning ties to the first index.
Then
\[
 \lambda_{\mathcal F}(Y)=\sum_i\lambda_i(B_i).
\]
For $\eta>0$, inner regularity gives compact $K_i\subset B_i$ with
$\lambda_i(B_i\setminus K_i)<\eta/n$. These compact sets are disjoint,
so \eqref{tensor-glue} gives $\lambda_{\mathcal F}(Y)\le1+\eta$, hence
$\lambda_{\mathcal F}(Y)\le1$.

Index these suprema by all finite subsets $\mathcal F$ of
$\{|\mu_{e,f}|:\|e\|,\|f\|\le1\}$. They form an increasing net of positive
measures of mass at most one. On $C(Y)_+$ define
\[
 L(g)=\sup_{\mathcal F}\int g\,d\lambda_{\mathcal F}.
\]
Directedness makes $L$ additive: finite sets nearly attaining the
suprema for $g$ and $h$ can be replaced by their union.
It is positively homogeneous and $L(g)\le\|g\|_\infty$.
It therefore extends to a positive bounded functional on $C(Y)$,
represented by a positive Radon measure $\nu$ with $\nu(Y)\le1$.
Each $\lambda_{\mathcal F}\le\nu$. Rescaling gives
\begin{equation}\label{tensor-measure}
 |\mu_{e,f}|\le\|e\|\|f\|\,\nu\qquad(e\in E,f\in F).
\end{equation}
This applies to an arbitrary, possibly uncountable family.

Choose an almost norm-minimizing lift of $p\in P$ to $T$, followed by an
almost norm-minimizing absolutely convergent elementary tensor expansion.
Apply \eqref{tensor-measure} term by term and take the infimum over lifts to obtain
\begin{equation}\label{tensor-domination}
 |\Phi(gp)|\le\left(\int|g|\,d\nu\right)\|p\|_P
 \qquad(g\in C(Y),p\in P).
\end{equation}

\emph{Patching.}
For a continuous scalar function $g$, write $\nu(g)=\int g\,d\nu$.
Fix $p\in P$, put $c=\sup_y\|p_y\|$, and let $\varepsilon>0$.
For every $y$, choose
\[
 r^y=\sum_m g_m^y p_m^y,\qquad
 g_m^y(y)=0,\qquad \|p-r^y\|_P<c+\varepsilon.
\]
Choose an open neighborhood $W_y$ on which
$\sum_m|g_m^y|\|p_m^y\|<\varepsilon$.
Take a finite subcover and a nonnegative continuous partition of unity
$h_i$ with $\operatorname{supp}h_i\subset W_{y_i}$. By \eqref{tensor-domination},
\[
 \begin{aligned}
 |\Phi(p)|
 &\le\sum_i\left[
   \nu(h_i)\|p-r^{y_i}\|_P+
   \nu\!\left(h_i\sum_m|g_m^{y_i}|\|p_m^{y_i}\|\right)\right]\\
 &\le(c+2\varepsilon)\nu(Y)\le c+2\varepsilon.
 \end{aligned}
\]
Let $\varepsilon\downarrow0$, then take the supremum over norm-one
functionals on $P$. This proves the norm identity.
For $g,h\ge0$, $g+h\le1$, the fibre inequality
\[
 \|(gp+hq)_y\|\le g(y)\|p_y\|+h(y)\|q_y\|
 \le\max\{\|p\|,\|q\|\}
\]
and the norm identity prove local $C(Y)$-convexity of $P$.
\end{proof}

\section{The endpoint amenability constant one}\label{app:one}

The following rigidity statement explains the strict lower bound
in Theorem~\ref{main}. The case of amenability constant one is
among the established positive cases recalled in~\cite{CFO14}.
We include a proof for the unital algebras considered here.

\begin{proposition}\label{one-rigidity}
If $A\subseteq\B(H)$ is norm closed, contains $I_H$, and
$\AM(A)=1$, then $A$ is selfadjoint.
\end{proposition}
\begin{proof}
Let $\rho:A\to\B(K)$ be a unital contractive representation,
let $M\subseteq K$ be a closed invariant subspace, and let
$P_M$ be the orthogonal projection onto $M$. For $\varepsilon>0$,
choose an approximate diagonal $(m_\lambda)$ of bound
$1+\varepsilon$. Apply the contractive linear map
\[
 A\pten A\longrightarrow\B(K),\qquad
 a\otimes b\longmapsto\rho(a)P_M\rho(b)
\]
to obtain operators $Q_\lambda$. Invariance gives
\[
 \operatorname{ran}Q_\lambda\subseteq M,
 \qquad Q_\lambda|_M=\rho(\pi(m_\lambda))|_M\longrightarrow I_M.
\]
Approximate centrality gives
$[\rho(a),Q_\lambda]\to0$ for every $a\in A$. A weak operator
cluster point is therefore a projection onto $M$, commutes with
$\rho(A)$, and has norm at most $1+\varepsilon$. Taking a
further weak operator cluster point as $\varepsilon\downarrow0$
gives such a projection of norm at most one. It is the orthogonal
projection $P_M$. Thus every closed invariant subspace of every
unital contractive representation of $A$ is reducing.

Put $B=C^*(A)$, and let $\varphi\in B^*$ annihilate $A$.
Realize $\varphi$ as a vector functional
\[
                  \varphi(b)=\langle\pi(b)\xi,\eta\rangle
\]
in a unital $*$-representation of $B$, using the polar
decomposition of a functional and its GNS representation.
The subspace $M=\overline{\pi(A)\xi}$ contains $\xi$ because
$A$ is unital, and $\eta\perp M$. The preceding argument
applies to $\pi|_A$, so $M$ reduces $\pi(A)$. Hence
$\pi(a^*)\xi=\pi(a)^*\xi\in M$ and $\varphi(a^*)=0$ for
every $a\in A$. Hahn--Banach separation and the norm closedness
of $A$ imply $a^*\in A$.
\end{proof}

\medskip
\noindent\textbf{AI declaration.} The proofs and the initial manuscript
were generated by ChatGPT which also assisted with subsequent
revisions and editing.

\end{document}